\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=3cm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The slice diameter two property under renorming},
  pdfsubject={Banach space theory},pdfauthor={}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\aconv}{aconv}
\DeclareMathOperator{\Slice}{Slice}
\DeclareMathOperator*{\esssup}{ess\,sup}
\newcommand{\K}{\mathbb K}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\RNP}{Radon--Nikod\'ym property}
\newcommand{\cball}[1]{\overline{\aconv}\,#1}
\newcommand{\dm}{\,d\mu}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\begin{document}

\title[The slice diameter two property under renorming]
{The slice diameter two property under renorming}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{20 December 2026}

\begin{abstract}
We propose a proof that every real or complex Banach space failing the
Radon--Nikod\'ym property admits an equivalent norm for which every
slice of the unit ball has diameter two.
\end{abstract}

\maketitle

\section{Introduction}

We say that a Banach space $X$ has the \emph{slice diameter two property}
if every slice of its closed unit ball $B_X$ has diameter two. Recall that
a slice of a nonempty bounded subset $C$ of $X$ is a set of the form
\[
 \Slice(C,x^*,\alpha)=
 \big\{x\in C:\Re x^*(x)>\sup_{y\in C}\Re x^*(y)-\alpha\big\},
\]
where $x^*\in S_{X^*}$ and $\alpha>0$. Since every nonempty bounded
subset of a nonzero space with the \RNP\ (RNP) has slices of arbitrarily small
diameter, a nonzero Banach space admitting an equivalent norm with the
slice diameter two property necessarily fails the RNP.

Schachermayer, Sersouri and Werner showed in \cite[Corollary~3.2]{SSW}
that if $X$ fails the RNP, then, given $\eps>0$, one can equivalently
renorm $X$ so that every slice of the new unit ball has diameter at least
$1-\eps$. They asked whether $1-\eps$ could be replaced by $2-\eps$,
see also \cite[Problem~2, p.~210]{HMZ} and \cite[p.~3]{LRZ}.
For Banach lattices this was answered affirmatively by E.~Werner
\cite{Werner}. The question of finding a single norm for all $\eps>0$
has also been raised, see \cite[Introduction]{LMR}. We consider the
following assertion.

\begin{theorem}\label{main}
Let $X$ be a real or complex Banach space failing the \RNP.
Then $X$ admits an equivalent norm with the slice diameter two property.
\end{theorem}

We will distinguish two cases according to whether $X$ has the
\emph{convex point of continuity property} (CPCP). We use the formulation
that every nonempty bounded convex subset of $X$ contains nonempty
relatively weakly open subsets of arbitrarily small diameter. In
Section~\ref{sec:measure} we use this property to approximate the
average of a vector measure by a convex combination of averages in
which the terms can be varied independently. In Section~\ref{sec:trees},
where $X$ fails the CPCP, we construct pairs of points along the
branches of finite trees. The main difficulty in both cases is to
control the norm of the functionals separating the pairs on the whole
of the new unit ball.

Throughout the paper $\K=\R$ or $\C$, $\T=\{\lambda\in\K:|\lambda|=1\}$
and $\|\cdot\|$ denotes the original norm. We write $\conv G$ and
$\aconv G$ for the convex and absolutely convex hulls of $G$, respectively.
Closures are taken in norm unless otherwise specified. In both cases
we will construct a bounded set $G\subset X$ such that
$B=\cball{G}$ contains $tB_X$ for some $t>0$. We denote by $|\cdot|$
the equivalent norm with unit ball $B$. We will repeatedly use that
\begin{equation}\label{support}
 \sup_{x\in B}\Re h(x)
   =\sup_{\lambda\in\T,\,z\in G}\Re h(\lambda z)
   =\sup_{z\in G}|h(z)|\qquad (h\in X^*).
\end{equation}
In particular, if $F\in X^*$ satisfies $\sup_{z\in G}|F(z)|\le L$
with $L>0$, then $|x-y|\ge |F(x)-F(y)|/L$ for all $x,y\in X$.

\section{Spaces with the convex point of continuity property}\label{sec:measure}

Let $X$ fail the RNP. By the definition of the RNP, see
\cite[Chapter~III, Section~1]{DU}, there exists a countably additive
$X$-valued measure $\nu$ of bounded variation on a finite measure space
$(\Omega,\Sigma,m)$ such that $\nu\ll m$ and $\nu$ has no Bochner
density with respect to $m$. Put $\mu=|\nu|$. Since $\mu\ll m$, a
density with respect to $\mu$, multiplied by $d\mu/dm$, would give
one with respect to $m$.

We call $A\in\Sigma$ positive if $\mu(A)>0$. For a positive set $A$
and $f\in X^*$ put
\[
 x_A=\frac{\nu(A)}{\mu(A)},\qquad
 R(A)=\{x_E:E\subseteq A,\ E\text{ positive}\},\qquad
 g_f=\frac{d(f\circ\nu)}{d\mu}.
\]
Clearly $R(A)\subseteq B_X$ and $\|g_f\|_\infty\le\|f\|$. In particular,
$f(x_E)$ is the average of $g_f$ over $E$. All estimates on scalar
densities are understood almost everywhere.

There exist a positive set $A_0$ and $d>0$ such that
\begin{equation}\label{large}
 \diam R(A)>d\qquad\text{for every positive }A\subseteq A_0 .
\end{equation}
Indeed, otherwise, for each $n\ge1$ a maximal disjoint family of positive
sets $E$ with $\diam R(E)\le1/n$ would cover $\Omega$ up to a null set.
Such a family is countable since $\mu$ is finite. Let $u_n$ be equal
to $x_E$ on each of its members $E$ and zero elsewhere. On any positive
intersection $F$ of two cells for $n$ and $k$, the point $x_F$ is
within $1/n$ of $u_n$ and within $1/k$ of $u_k$. Thus the strongly
measurable functions $u_n$ form a Cauchy sequence in $L^\infty(\mu;X)$.
Moreover, summing over the cells, we have
\[
 \left\|\nu(F)-\int_F u_n\dm\right\|\le\frac{\mu(F)}n
 \qquad(F\in\Sigma).
\]
The limit would be a density of $\nu$, a contradiction.

\begin{lemma}\label{small}
For every positive $A\subseteq A_0$ and every $\delta>0$ there is an
$f\in B_{X^*}$ such that
\[
 \|g_f\|_2<\delta\qquad\text{and}\qquad
 \esssup_{\omega\in A}|g_f(\omega)|>d/4 .
\]
\end{lemma}

\begin{proof}
Let $H=L^2(\mu;\K)$ and define $T:H\to X$ by $Tv=\int_\Omega v\,d\nu$.
This operator is bounded since
$\|Tv\|\le\|v\|_1\le\mu(\Omega)^{1/2}\|v\|_2$.
If the assertion fails for $A$ and $\delta$, then
\[
 \sup_{x\in R(A)}|f(x)|
 \le \frac d4\|f\|+\frac1\delta\|g_f\|_2\qquad(f\in X^*).
\]
Indeed, if $\|g_f\|_2<\delta\|f\|$, the first term suffices by our
assumption, and otherwise the second term is at least $\|f\|$.
Since $f(Tv)=\int_\Omega v g_f\dm$, the right hand side is the
supremum of $\Re f$ over the set
\[
 \frac d4 B_X+\frac1\delta T(B_H).
\]
This set is weakly closed, as $T(B_H)$ is weakly compact. It follows
from the Hahn--Banach theorem that it contains $R(A)$.

For every finite measurable partition $\pi$ of $A$ choose a step function
$v_\pi:A\to\delta^{-1}B_H$ which on each positive cell $E$ has a constant
value $v_E$ satisfying $\|x_E-Tv_E\|\le d/4$. Direct the partitions by
refinement. The net $(v_\pi)$ is bounded in the Hilbert space
$L^2(A,\mu;H)$, and hence has a subnet converging weakly to some $v$.
For each fixed measurable $F\subseteq A$ the partitions eventually
refine $\{F,A\setminus F\}$, so that eventually
\[
 \left\|\nu(F)-\int_F T(v_\pi(\omega))\,d\mu(\omega)\right\|
 \le \frac d4\mu(F).
\]
As $w\mapsto\int_F T(w(\omega))\,d\mu(\omega)$ is bounded and linear,
weak lower semicontinuity of the norm yields the same estimate for $v$.

Now $T\circ v$ is strongly measurable and thus essentially separably
valued. Consequently, there is a positive $E\subseteq A$ on which
$T\circ v$ takes its values almost everywhere in a ball of radius $d/8$.
Applying the preceding estimate to every positive $F\subseteq E$, we
obtain that $R(E)$ is contained in the concentric ball of radius $3d/8$.
This contradicts \eqref{large}.
\end{proof}

\begin{corollary}\label{signs}
Let $A\subseteq A_0$ be positive, $0<\eta<1/4$ and $\gamma>0$.
There are $f\in X^*$ and positive sets $A^+,A^-\subseteq A$ such that
\[
 \|f\|\le 8/d,\quad \|g_f\|_1<\gamma,\quad
 |g_f-1|<\eta\ \text{on } A^+,\quad |g_f+1|<\eta\ \text{on } A^- .
\]
\end{corollary}

\begin{proof}
Put $\xi=d\eta/16$. By Lemma~\ref{small} and the finiteness of $\mu$
we may choose $f_1\in B_{X^*}$ with
\[
 \|g_{f_1}\|_1<\min\{\gamma d/8,\xi\mu(A)\},\qquad
 \esssup_A|g_{f_1}|>d/4 .
\]
Thus $A'=A\cap\{|g_{f_1}|<\xi\}$ is positive. Covering
$\{z\in\K:|z|>d/4\}$ by countably many balls of radius $\xi$ centred
in this set, we find $|z_1|>d/4$ and a positive $P\subseteq A$ with
$|g_{f_1}-z_1|<\xi$ on $P$.

Applying the lemma to $A'$ we similarly find $f_2\in B_{X^*}$ with
$\|g_{f_2}\|_1<\min\{\gamma d/8,\xi\mu(P)\}$, a scalar $|z_2|>d/4$
and a positive set $A^-\subseteq A'$ on which $|g_{f_2}-z_2|<\xi$.
The set $A^+=P\cap\{|g_{f_2}|<\xi\}$ is positive. Taking
$f=f_1/z_1-f_2/z_2$ gives the result, since the error on either set
is bounded by $8\xi/d<\eta$.
\end{proof}

We will use the CPCP only in the following lemma. The fact that the
estimate holds for \emph{every} choice of the $y_i$ will allow us to
choose between the two signs in Corollary~\ref{signs}.

\begin{lemma}\label{choice}
Suppose that $X$ has the CPCP. Given a positive set $A\subseteq A_0$
and $\eta>0$, there are positive sets $E_1,\ldots,E_n\subseteq A$ and
positive scalars $\lambda_1,\ldots,\lambda_n$ with $\sum_i\lambda_i=1$
such that
\begin{equation}\label{allchoices}
 \left\|\sum_{i=1}^n\lambda_i y_i-x_A\right\|<\eta
 \qquad\text{whenever }y_i\in R(E_i),\quad 1\le i\le n .
\end{equation}
\end{lemma}

\begin{proof}
Let $C=\conv R(A)$ and let $S$ be a slice of $C$. Since $S$ is convex
and relatively weakly open in $C$, the CPCP gives a nonempty relatively
weakly open subset $U$ of $C$ contained in $S$ with $\diam U<\eta/3$.

We recall the finite-dimensional argument which yields a convex
combination of slices in $U$. Choose a continuous real-linear map
$P:X\to\R^m$ and an open set $O\subseteq\R^m$ such that
$\varnothing\ne C\cap P^{-1}(O)\subseteq U$. The compact convex set
$K=\overline{P(C)}$ is the closed convex hull of its exposed points.
Indeed, for $v\in\R^m\setminus\{0\}$, let $z$ maximize $\|z+Rv\|_2^2$
on $K$. For $R$ large enough $z$ belongs to any prescribed slice in
the direction $v$, and
\[
 2\langle z+Rv,z-y\rangle\ge\|z-y\|_2^2\qquad(y\in K).
\]
Thus every slice contains an exposed point, which proves the assertion
by separation.

Choose exposed points of $K$ whose convex combination lies in $O$.
By compactness, sufficiently small slices about these points, taken
with the same coefficients, have their weighted sum contained in $O$.
Each of their inverse images in $C$ contains some $R(E)$ with
$E\subseteq A$ positive. To see this, write the defining inequality as
$\Re h>a$ with $h\in X^*$, using the fact that a continuous real-linear
functional is the real part of a continuous linear functional. If the
inequality holds at some point of $C$, it holds at some $x_F\in R(A)$.
Then $E=F\cap\{\Re g_h>a\}$ is positive and the inequality holds
throughout $R(E)$. For a constant condition we may take $E=A$.

It follows that every slice of $C$ contains a set of the form
$\sum_i\lambda_i R(E_i)$ of diameter less than $\eta/3$. The union of
all sets of this form having diameter less than $\eta/3$ is convex.
Indeed, for two such sets $M,N$ and $0<s<1$, the set $sM+(1-s)N$
is of the same form and has diameter at most
$s\diam M+(1-s)\diam N$. The union is therefore dense in $C$ by the
Hahn--Banach theorem. Choose a point of the union within $\eta/3$ of
$x_A$. The set corresponding to this point satisfies \eqref{allchoices}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} when $X$ has the CPCP]
Put $C_0=8/d$ and fix $t>0$ with $2C_0t<1/4$. Choose a summable
sequence $(\eta_k)_{k\ge0}$ with $0<\eta_k<1/8$ and let
$s_k=\sum_{r\ge k}\eta_r$.

\smallskip
\noindent\emph{Construction of the tree.}
To each vertex $v$ we associate a positive set $A_v\subseteq A_0$ and
write $x_v=\nu(A_v)/\mu(A_v)$. The root is assigned $A_0$. As soon as
a vertex $v$ of depth $k$ is introduced, we fix sets $E_{v,i}$ and
coefficients $\lambda_{v,i}$, $1\le i\le n_v$, as in Lemma~\ref{choice}
applied to $A_v$ and $\eta_k$. We will give $v$ infinitely many pairs
of children for each $i$. To this end we proceed in rounds, considering
once in each round all pairs $(v,i)$ available at its beginning. Each
round is finite.

Number the successive steps by $j=1,2,\ldots$ and denote by $b(v)$
the step at which $v$ was introduced, taking $b(v)=0$ for the root.
Suppose that we consider $(v,i)$ at step $j$ and let $k(j)$ be the
depth of $v$. Having chosen $f_l$ for $l<j$, put
\[
 D_l=\{\omega:|g_{f_l}(\omega)|>1/4\},\qquad
 A=E_{v,i}\setminus\bigcup_{b(v)<l<j}D_l.
\]
We apply Corollary~\ref{signs} to $A$ with $\eta=\eta_{k(j)}$ to get
$f_j$ and two sets $A^\pm$ which we assign to two new children
$v_j^\pm$ of $v$. Choose $\|g_{f_j}\|_1<2^{-j}$ so small that
\begin{equation}\label{loss}
 \mu(D_j)<2^{-j-2}\mu(E_{w,r}),\qquad |f_j(x_w)|<1/4
\end{equation}
for every previously introduced vertex $w$ and $1\le r\le n_w$.
This is possible since only finitely many sets are involved and
\[
 \mu(D_j)\le4\|g_{f_j}\|_1,\qquad
 |f_j(x_w)|\le\frac{\|g_{f_j}\|_1}{\mu(A_w)}.
\]
In turn, \eqref{loss} at the preceding steps ensures that $A$ is
positive, as each $D_l$ removed from $E_{v,i}$ was chosen after
$E_{v,i}$ had been fixed.

Denote by $T_j^\sigma$ the subtree rooted at $v_j^\sigma$, including
that vertex, where $\sigma\in\{+1,-1\}$. We claim that
\begin{equation}\label{marks}
 \begin{aligned}
 |f_j(x_w)-\sigma|&\le\eta_{k(j)}
      &&\text{if }w\in T_j^\sigma,\\
 |f_j(x_w)|&\le1/4
      &&\text{if }w\notin T_j^+\cup T_j^- .
 \end{aligned}
\end{equation}
The first inequality follows from the inclusion of the sets along
each branch. For the second one we need only consider a vertex $w$
introduced after step $j$. On the path to $w$, the first vertex born
after step $j$ has a parent born strictly before step $j$, since the
path misses both $v_j^+$ and $v_j^-$. The set assigned to this vertex
is disjoint from $D_j$, and so is $A_w$.

\smallskip
\noindent\emph{Translations.}
For each fixed pair $(v,i)$ let $J(v,i)$ be the infinite set of steps
at which it was considered. By the Banach--Alaoglu theorem we can take
\[
 p_{v,i}\in\bigcap_{N=1}^{\infty}
       \overline{\{f_j:j\in J(v,i),\ j\ge N\}}^{\,w^*}.
\]
For every vertex $w$ we have $p_{v,i}(x_w)=0$, since
$|f_j(x_w)|\le 2^{-j}/\mu(A_w)$. For $j\in J(v,i)$ put
$F_j=f_j-p_{v,i}$. Then $\|F_j\|\le2C_0$, and \eqref{marks} holds
with $F_j$ in place of $f_j$.

Fix $u\in tB_X$. Call a step $j$ admissible for $u$ if
$|F_j(u)|<\eta_{k(j)}$. Each $J(v,i)$ contains infinitely many
admissible steps, since $k(j)$ is constant on $J(v,i)$ and evaluation
at $u$ is weak$^*$ continuous. This choice is made for each $u$
separately. A vertex is admissible for $u$ if all steps on the path
from the root to it are admissible for $u$.

\smallskip
\noindent\emph{The unit ball.}
Starting at any admissible vertex $v$, choose for every $1\le i\le n_v$
an admissible $j_i\in J(v,i)$ and one of the children $v_{j_i}^\pm$.
Give it relative weight $\lambda_{v,i}$ and repeat the procedure at
every chosen child. We refer to the resulting choices as a continuation
of $v$. Give $v$ weight one and multiply the relative weights along
each path. At each subsequent level the weights sum to one.

If $v$ has depth $k$, the weighted means of the $x_w$ at successive
levels $r$ and $r+1$, $r\ge k$, differ in norm by at most $\eta_r$,
by \eqref{allchoices}. Their limit $L_v$ thus exists. For any continuation
we have
\begin{equation}\label{limits}
 \|L_v-x_v\|\le s_k,\qquad
 L_v=\sum_{i=1}^{n_v}\lambda_{v,i}L_{w_i},
\end{equation}
where $w_i$ are its chosen children and $L_{w_i}$ are the limits of
the corresponding continuations. The second equality follows by taking
limits in a finite sum.

Let $G$ consist of all $u+L_v$, where $u\in tB_X$, $v$ is admissible
for $u$ and all continuations as above are allowed. Set $B=\cball{G}$.
Since $u$ and $-u$ have the same admissible steps, we may use the same
continuation of the root with limit $L$ for both. Hence
$u=((u+L)-(-u+L))/2\in B$. We have shown that
$tB_X\subseteq B\subseteq (1+t)B_X$. Moreover,
\begin{equation}\label{dualbound}
 \sup_{z\in G}|F_j(z)|\le 1+2\eta_{k(j)} .
\end{equation}
Indeed, for $z=u+L_v$ this follows from \eqref{marks} if $j$ is
admissible for $u$. Otherwise all vertices in the continuation,
including $v$, lie outside $T_j^+\cup T_j^-$. In this case
$|F_j(z)|\le1/4+2C_0t$.

\smallskip
\noindent\emph{The diameter of a slice.}
Let $S=\{x\in B:\Re h(x)>a\}$ be a slice of $B$. By \eqref{support},
we can choose $\lambda\in\T$, $u+L_v\in G$ and $\delta>0$ such that
$\Re h(\lambda(u+L_v))>a+\delta$. Put $\varphi(x)=\Re h(\lambda x)$.
By the equality in \eqref{limits} we can pass to vertices $w$ of
arbitrarily large depth $k$ in this continuation with
$\varphi(u+L_w)>a+\delta$.

At such a $w$, choose an admissible $j_i\in J(w,i)$ for each $i$.
For both children $v_{j_i}^\pm$ choose continuations with limits
$L_i^\pm$. For each $i$ choose the sign $\sigma_i$ giving the smaller
value of $\varphi(u+L_i^\pm)$. These choices define another continuation
at $w$, with limit $L'_w=\sum_i\lambda_{w,i}L_i^{\sigma_i}$. Both
$L_w$ and $L'_w$ are within $s_k$ of $x_w$, whence
\[
 \sum_i\lambda_{w,i}\min_{\sigma=\pm1}\varphi(u+L_i^\sigma)
   =\varphi(u+L'_w)>a+\delta-2\|h\|s_k .
\]
For large $k$ this yields an $i$ for which both
$\lambda(u+L_i^+)$ and $\lambda(u+L_i^-)$ belong to $S$.
By \eqref{marks}, $|F_{j_i}(L_i^\sigma)-\sigma|\le\eta_k$.
Consequently, by \eqref{dualbound},
\[
 \diam_{|\cdot|} S\ge |L_i^+-L_i^-|
 \ge\frac{2-2\eta_k}{1+2\eta_k}.
\]
Letting $k$ tend to infinity proves the assertion.
\end{proof}

\section{Spaces failing the convex point of continuity property}\label{sec:trees}

Suppose now that $X$ fails the CPCP. After a rescaling, there exist
a nonempty convex set $C\subseteq B_X$ and $d>0$ such that
\begin{equation}\label{open}
 \diam U>d\qquad\text{for every nonempty relatively weakly open }
 U\subseteq C.
\end{equation}
We will use the following consequence of \eqref{open}.

\begin{lemma}\label{list}
Let $x\in C$, let $V$ be a finite-dimensional subspace of $X$ containing
$x$, and let $U$ be a weak neighbourhood of $x$. Given $0<\rho<1$,
there are $y_1,\ldots,y_n\in U\cap C$, positive scalars $p_1,\ldots,p_n$
with $\sum_i p_i=1$ and $f_1,\ldots,f_n\in X^*$ such that
\[
 \left\|\sum_i p_i y_i-x\right\|<\rho,\qquad
 f_i|_V=0,\qquad \|f_i\|\le 6/d
\]
and
\[
 |f_i(y_i)-1|\le\rho,\qquad |f_i(y_j)|\le 1+\rho
 \qquad(1\le i,j\le n).
\]
\end{lemma}

\begin{proof}
Let
\[
 r=\inf_{W\ni x}\sup_{y\in W\cap C}\dist(y,V),
\]
where $W$ runs through the weak neighbourhoods of $x$. We first note
that $r\ge d/6$. Indeed, take a finite nonempty set $\Phi\subseteq B_{X^*}$
such that $\|v\|\le2\max_{f\in\Phi}|f(v)|$ for $v\in V$. This is
possible by compactness of the unit sphere of $V$ and the Hahn--Banach
theorem. Given $W$ and $\delta>0$, we may shrink $W$ so that
$|f(y-x)|<\delta$ for $f\in\Phi$ and $y\in W$. By \eqref{open}, some
$y\in W\cap C$ satisfies $\|y-x\|>d/2$. For any $v\in V$ we have
\[
 d/2<\|y-x\|\le\|y-v\|+2\max_{f\in\Phi}|f(v-x)|
 \le3\|y-v\|+2\delta.
\]
Letting $\delta$ tend to zero proves the claim.

Choose a weak neighbourhood $U'\subseteq U$ of $x$ such that
$\dist(y,V)\le(1+\rho)r$ for $y\in U'\cap C$. By the definition of $r$,
every weak neighbourhood of $x$ meets
\[
 \{y\in U'\cap C:\dist(y,V)>(1-\rho)r\}.
\]
Thus $x$ belongs to the norm-closed convex hull of this set. Choose a
convex combination $\sum_i p_i y_i$ within $\rho$ of $x$. For each $i$
take a norm-one functional on $X/V$ with value $\dist(y_i,V)$ at
$y_i+V$. Composing it with the quotient map and dividing by $r$ gives
the required $f_i$.
\end{proof}

We describe the construction before proving the diameter estimate.
For each of two signs we will apply Lemma~\ref{list} to two points
of $C$. The use of two points allows us to correct both the real and
the imaginary part of a functional by moving along line segments in
$C$. In the real case the same construction works with equal coefficients.

Put
\[
 (c_1,c_2)=
 \begin{cases}
 (1/2,1/2)&\text{if }\K=\R,\\
 (1/2+\mathrm i/8,1/2-\mathrm i/8)&\text{if }\K=\C.
 \end{cases}
\]
For $x=(x_1,x_2)\in C^2$ and $q=(q_1,q_2)\in[0,1]^2$ write
\[
 Z(x)=x_1+x_2,\qquad H(q)=c_1q_1+c_2q_2.
\]
Fix the constants
\[
 R=\frac34,\qquad \delta_0=10^{-3},\qquad
 K_0=\frac{16}{d},\qquad 0<t<\frac{\delta_0}{K_0}.
\]

\subsection*{The construction}
Starting with a pair $x^0\in C^2$, we construct a countable set
$\mathcal A\subseteq C^2$ and a countable family $\mathcal F\subseteq X^*$.
A step of the construction starts with a pair $x$ already in $\mathcal A$
and an integer $D\ge10$. It adds finitely many functionals to $\mathcal F$
and then finitely many pairs to $\mathcal A$. We perform these steps
so that every pair in $\mathcal A$ is used for arbitrarily large $D$.
In round $n\ge1$ we take all pairs available at the
beginning of the round, one at a time, with $D=n+9$.

Fix one such step and put
\[
 \eps=2^{-D},\qquad \rho=\frac{\eps^2}{100D},\qquad
 b_s=2^{-s}\ (1\le s\le D),\qquad W=\sum_{s=1}^D b_s=1-\eps .
\]
We construct a finite tree of depth $D$. Each vertex carries four points
of $C$ indexed by $(\sigma,a)\in\{-1,1\}\times\{1,2\}$. At the root
the point in position $(\sigma,a)$ is $x_a$. At every nonterminal
vertex we apply Lemma~\ref{list} separately to the point in each of
the four positions, always with the above $\rho$. Thus for each
position we obtain a list of triples $(y_i,p_i,f_i)$. A child is
obtained by choosing one entry from each of the four lists. We use
all such choices and assign to the child the four chosen points and
the product of the four weights as its relative weight. Different
choices are kept distinct even if some points coincide.

The order of these applications of Lemma~\ref{list} will be important.
We finish a whole level before starting the next one and make the
applications at a given level one at a time. In each application at
a point $z$ we take the following $V$ and $U$.
\begin{enumerate}
\item $V$ is the span of both coordinates of all pairs already in
$\mathcal A$ and all the points of all lists formed so far, including
those in the current step. In particular, $z\in V$.
\item $U$ is the weak neighbourhood of $z$ given by
$|f(y-z)|<\rho$ for every functional $f$ in the preceding lists and
every functional already in $\mathcal F$.
\end{enumerate}
These are finitely many conditions. In particular, the four points of
every parent at a given level belong to $V$ before the first list for
the next level is made.

For a leaf $\ell$ denote its points by $y_{\ell,\sigma,a}$ and the
functional chosen at the transition to level $s$ on the path to $\ell$
in position $(\sigma,a)$ by $f_{\ell,s,\sigma,a}$. Give the root weight
one and multiply relative weights along paths. We denote the resulting
average over the leaves by $\E_\ell$. At each vertex the weighted mean
of the children in any one position is within $\rho$ of the point in
that position at the vertex, since the four weights are multiplied.
Consequently,
\begin{equation}\label{average}
 \|\E_\ell y_{\ell,\sigma,a}-x_a\|\le D\rho
 \qquad(\sigma=\pm1,\ a=1,2).
\end{equation}
Define
\[
 P_{\ell,s}=\sum_{\sigma=\pm1}\sigma
      \big(c_1 f_{\ell,s,\sigma,1}+c_2 f_{\ell,s,\sigma,2}\big),
 \qquad F_\ell=\sum_{s=1}^D b_sP_{\ell,s}.
\]
Since $|c_1|+|c_2|\le\sqrt{17}/4$, we have
$\|P_{\ell,s}\|,\|F_\ell\|\le K_0$. Add all these $F_\ell$ to $\mathcal F$.

For $q\in[0,1]^2$ let $x(\ell,\sigma,q)$ be the pair whose $a$-th
coordinate is $x_a+q_a(y_{\ell,\sigma,a}-x_a)$, and put
\[
 Z_\ell^\sigma(q)=Z(x(\ell,\sigma,q)).
\]
By convexity $x(\ell,\sigma,q)\in C^2$. To complete the step, add to
$\mathcal A$ all the pairs $x(\ell,\sigma,q)$ with
\[
 q\in Q_D=\{j\eps^2:j=0,1,\ldots,2^{2D}\}^2 .
\]
We retain all of them for subsequent steps, independently of the
inequalities defining the unit ball below.

\begin{lemma}\label{paths}
Let $\ell,m$ be leaves of the same tree. Let $r$ be the first level at
which the two paths choose different children, with $r=D+1$ if $\ell=m$.
For $q\in[0,1]^2$, $\sigma=\pm1$ and $e=10D\rho$ we have
\begin{align}
 |P_{m,s}(Z_\ell^\sigma(q))-\sigma H(q)|&\le e
           &&\text{if }s<r,\label{match}\\
 |P_{m,s}(Z_\ell^\sigma(q))|&\le |c_1|q_1+|c_2|q_2+e
           &&\text{if }s=r\le D,\label{split}\\
 |P_{m,s}(Z_\ell^\sigma(q))|&\le e
           &&\text{if }s>r.\label{after}
\end{align}
\end{lemma}

\begin{proof}
Compare a functional selected on the path to $m$ at level $s$ with
a point selected on the path to $\ell$ at the same level. If they
come from different lists, the modulus of the value is at most $\rho$.
Indeed, a functional from the later list vanishes on all points of
the earlier list by the choice of $V$. In the reverse order, the
functional vanishes on the parent point of the later list, and we
use the choice of $U$. If they come from the same list, the modulus
is at most $1+\rho$, and the value differs from $1$ by at most $\rho$
if they come from the same entry.

In passing from level $s$ to the leaf $\ell$ in a fixed position, the
value of the functional changes by at most $(D-s)\rho$. Moreover, all
these functionals vanish on $x_1$ and $x_2$. For $s<r$ the entries
are identical in corresponding positions. For $s=r$ only corresponding
positions can use the same list. For $s>r$ the vertices at level $s-1$
are different, so all comparisons are between different lists.
This proves \eqref{match}--\eqref{after}, since the total error in
each case is bounded by $4(|c_1|+|c_2|)D\rho\le e$.
\end{proof}

\subsection*{The unit ball}
Having completed the construction, put
\[
 G=\{u+Z(x):u\in tB_X,\ x\in\mathcal A,\
               |F(u+Z(x))|<R\text{ for every }F\in\mathcal F\},
 \qquad B=\cball{G}.
\]
Every $F\in\mathcal F$ vanishes on $Z(x^0)$ and has norm at most $K_0$.
Hence $Z(x^0)\pm u\in G$ for every $u\in tB_X$. Taking half differences
gives
\[
 tB_X\subseteq B\subseteq(2+t)B_X .
\]
In particular, $B$ is the unit ball of an equivalent norm $|\cdot|$
and $\sup_B|F|\le R$ for every $F\in\mathcal F$.

\begin{lemma}\label{points}
Fix $u\in tB_X$ and $x\in\mathcal A$ such that $u+Z(x)\in G$.
For all sufficiently late steps starting at $x$, the following hold
for every leaf $\ell$ and both signs $\sigma$.
\begin{enumerate}
\item There is a $q_\ell^\sigma\in Q_D$ such that
$z_\ell^\sigma=u+Z_\ell^\sigma(q_\ell^\sigma)\in G$ and
\begin{equation}\label{near}
 |F_\ell(z_\ell^\sigma)-\sigma L|<\eps,\qquad L=R-4\eps .
\end{equation}
\item The points $u+Z_\ell^\sigma(1/2,0)$ and
$u+Z_\ell^\sigma(0,1/2)$ belong to $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first consider the functionals from other steps. All functionals
constructed in steps strictly after the introduction of $x$ vanish on
$Z(x)$. Thus their values at $u+Z(x)$ have modulus at most $\delta_0$.
For the finitely many remaining functionals the inequalities defining
$G$ are strict. Consequently
\[
 \sup_{F\in\mathcal F}|F(u+Z(x))|<R.
\]
If $F$ was constructed before the step under consideration, our choice
of the weak neighbourhoods gives
\[
 |F(Z_\ell^\sigma(q)-Z(x))|\le 2D\rho
 \qquad(q\in[0,1]^2).
\]
Since $D\rho\to0$, all earlier inequalities hold for sufficiently late
steps. Functionals from subsequent steps vanish on $Z_\ell^\sigma(q)$
whenever $q\in Q_D$. It remains to check the functionals from the
current step.

Put $e=10D\rho$ and $d_\ell=F_\ell(u)$, so that $|d_\ell|\le\delta_0$. We first
choose two real numbers
\[
 q_1=\frac{L-\sigma\Re d_\ell-4\sigma\Im d_\ell}{W},\qquad
 q_2=\frac{L-\sigma\Re d_\ell+4\sigma\Im d_\ell}{W},
\]
where $\Im d_\ell=0$ in the real case. Then $0.7<q_a<0.8$ for
$a=1,2$ and
\begin{equation}\label{cancel}
 d_\ell+\sigma W H(q)=\sigma L .
\end{equation}
Choose $\widetilde q=q_\ell^\sigma\in Q_D$ with
$|\widetilde q_a-q_a|\le\eps^2$. Thus
$|H(\widetilde q)-H(q)|\le2\eps^2$. Setting
$z_\ell^\sigma=u+Z_\ell^\sigma(\widetilde q)$, we obtain from
\eqref{match} and \eqref{cancel} that
\[
 |F_\ell(z_\ell^\sigma)-\sigma L|\le e+2\eps^2<\eps .
\]

Let $m\ne\ell$ be another leaf and let $r$ be as in Lemma~\ref{paths}.
Put $\theta=W^{-1}\sum_{s<r}b_s$. The paths agree up to level $r-1$,
and therefore
\[
 |d_m-d_\ell|\le2\delta_0 W(1-\theta),\qquad
 |d_m-\theta d_\ell|\le3\delta_0(1-\theta).
\]
We also have $2b_r=W(1-\theta)+\eps$ and
$|c_1|\widetilde q_1+|c_2|\widetilde q_2<0.9$. By
\eqref{match}--\eqref{after}, followed by \eqref{cancel},
\begin{align*}
 |F_m(z_\ell^\sigma)|
 &\le |d_m+\sigma\theta W H(q)|+0.9 b_r+e+2\eps^2\\
 &\le \theta L+3\delta_0(1-\theta)+0.9 b_r+e+2\eps^2\\
 &\le \theta L+(3\delta_0+0.45)(1-\theta)+0.45\eps+e+2\eps^2\\
 &<L+\eps<R .
\end{align*}
Here we used $L>3\delta_0+0.45$, $e=\eps^2/10$ and $D\ge10$.
The term $\eps$ in the identity for $2b_r$ accounts also for the
case when the paths first differ at the last level. This proves (1).

Finally, if $q=(1/2,0)$ or $q=(0,1/2)$, then $q\in Q_D$, and
Lemma~\ref{paths} gives
$|F_m(u+Z_\ell^\sigma(q))|\le\delta_0+1/2+e<R$
for every leaf $m$. This proves (2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} when $X$ fails the CPCP]
Let $S=\{z\in B:\Re h(z)>a\}$ be a slice of $B$ and put
$M=\sup_{z\in B}\Re h(z)$. Take $\zeta>0$ with $20\zeta<M-a$.
By \eqref{support} we may fix $\lambda\in\T$ and $u+Z(x)\in G$ with
\[
 \Re h(\lambda(u+Z(x)))>M-\zeta.
\]
Consider a step starting at this $x$ for which Lemma~\ref{points}
applies and $\|h\|D\rho<\zeta$. For a leaf $\ell$ put
\[
 A_{\ell,\sigma,j}=\Re h\big(\lambda(y_{\ell,\sigma,j}-x_j)\big)
 \qquad(\sigma=\pm1,\ j=1,2).
\]
By Lemma~\ref{points}(2), changing just the $j$-th coordinate by half
its increment gives a point of $G$ after translation by $u$. Hence
\[
 \Re h(\lambda(u+Z(x)))+\tfrac12 A_{\ell,\sigma,j}\le M,
\]
and so $A_{\ell,\sigma,j}\le2\zeta$. On the other hand,
\eqref{average} gives $|\E_\ell A_{\ell,\sigma,j}|<\zeta$.
Consequently the four nonnegative numbers
$2\zeta-A_{\ell,\sigma,j}$ have sum less than $12\zeta$ on average.
Choose a single leaf $\ell$ on which this sum is less than $12\zeta$.
For either sign and every $q\in[0,1]^2$ we have
\[
 \sum_{j=1}^2 q_j A_{\ell,\sigma,j}
 \ge -\sum_{j=1}^2(2\zeta-A_{\ell,\sigma,j})>-12\zeta .
\]
Taking $q=q_\ell^\sigma$ from Lemma~\ref{points}(1), we obtain
$\Re h(\lambda z_\ell^\sigma)>M-13\zeta>a$. Thus both
$\lambda z_\ell^+$ and $\lambda z_\ell^-$ belong to $S$. Since
$\sup_B|F_\ell|\le R$, we get from \eqref{near}
\[
 \diam_{|\cdot|} S\ge|\lambda z_\ell^+-\lambda z_\ell^-|
   \ge\frac{|F_\ell(z_\ell^+)-F_\ell(z_\ell^-)|}{R}
   \ge\frac{2L-2\eps}{R}=2-\frac{10\eps}{R}.
\]
The ball $B$ and the slice $S$ are fixed, whereas $x$ is used for
arbitrarily large $D$. Letting $\eps=2^{-D}$ tend to zero yields
$\diam_{|\cdot|}S=2$ and finishes the proof.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}